\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=1.16in,letterpaper]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Explicit Game with a Non-Hyperlinear Solution Group},pdfauthor={Junkai Wang and Yizhuo Zhou}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\St}{\mathrm{St}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\R}{\mathcal R}
\newcommand{\W}{\mathcal W}
\newcommand{\id}{\mathrm{id}}
\newcommand{\spw}{\mathrm{sp}}
\newcommand{\crw}{\mathrm{cr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hs}{\mathcal S_2}
\newcommand{\one}{\mathbf 1}
\newcommand{\wstar}{\omega^*}
\newcommand{\wqc}{\omega_{\mathrm{qc}}}
\allowdisplaybreaks[1]
\title[An explicit game with a non-hyperlinear solution group]{An Explicit Game with a Non-Hyperlinear Solution Group}
\author{Junkai Wang}
\address[Junkai Wang]{Tsinghua University, Haidian District, Beijing 100084, China}
\author{Yizhuo Zhou}
\address[Yizhuo Zhou]{Department of Physics and Astronomy, University of California, Riverside, CA, 92507, USA}
\thanks{The authors are listed in alphabetical order by surname.}
\date{}
\begin{document}
\begin{abstract}
We construct a finite system of binary equations, each involving three variables, whose solution group contains a nontrivial central involution killed by every homomorphism into a tracial matrix ultraproduct. The construction uses a permutation representation on the Cartesian square of a group. It embeds an involutory presentation in its wagon-wheel solution group whenever the boundary words have length at least two, with no restriction on repeated letters. The embedding induces the full profinite topology on the original group. We give explicit estimates for restriction of approximate representations and a finite-dimensional comparison of conditional expectations in the normalization argument. A second consequence concerns arbitrary unitary representations in which the central involution acts by minus the identity. The norm of the incidence-weighted sum of the generators, even with arbitrary operator contractions as tensor coefficients, is bounded by $2\omega^*-1$, where $\omega^*$ is the finite-dimensional tensor value. For the specified system $\omega^*<1$, giving uniform expansion on the Hilbert--Schmidt class and entropy growth under averaged conjugation.
\end{abstract}
\maketitle

\section{Introduction}

Let $J$ be a central involution in a finitely presented group $\Gamma$. There are two quite different ways to test whether $J$ is trivial. One can let $\Gamma$ act on a set and look for a point moved by $J$. One can also substitute unitary matrices for the generators, allow a small error in each defining relation, and ask whether the matrix assigned to $J$ stays a definite distance from the identity. For the group constructed here, a permutation action detects $J$, whereas the second test fails in every dimension as the error tends to zero.

The local structure of the presentation is particularly simple. For a binary matrix $A$ and a vector $b$ over $\F_2$, write $S_i$ for the support of the $i$th row. The \emph{solution group} $\Gamma(A,b)$ has generators $J,x_1,\ldots,x_n$ and relations
\begin{equation}\label{eq:solution}
 \begin{gathered}
 J^2=1,\quad x_j^2=1,\quad [J,x_j]=1,\\
 [x_j,x_k]=1\quad(j,k\in S_i),\qquad
 \prod_{j\in S_i}x_j=J^{b_i}.
 \end{gathered}
\end{equation}
Here $[a,b]=aba^{-1}b^{-1}$. The order of the row product is immaterial. In our example every $S_i$ has three elements. The subgroup generated by such a row together with $J$ is a quotient of $C_2^3$. The obstruction to approximation comes from the way these finite abelian groups intersect.

\subsection{Results}
Give $M_d(\C)$ its normalized trace $\tr_d=d^{-1}\operatorname{Tr}$ and write $\|x\|_{2,d}^2=\tr_d(x^*x)$. We use tracial matrix ultraproducts
\[
 \M=\prod_{n\to\U}(M_{d_n}(\C),\tr_{d_n}),
\]
with $\U$ a free ultrafilter on the positive integers and $d_n\ge1$ arbitrary. A countable group is hyperlinear if it embeds in $U(\M)$ for some such choice.

\begin{theorem}\label{th:main}
The rules in Sections~\ref{sec:source} and~\ref{sec:literal} specify a finite binary system with $3M$ rows and $364+4M$ columns. Every row has weight three and exactly one entry of $b$ is nonzero. In $\Gamma=\Gamma(A,b)$ one has
\[
 J\ne1,\qquad \pi(J)=1
 \quad\text{for every homomorphism }\pi\colon\Gamma\longrightarrow U(\M)
\]
for every tracial matrix ultraproduct $\M$. In particular $\Gamma$ is non-hyperlinear. For the uniform incidence distribution the associated linear system game has values
\[
 \omega_{\rm c}=1-\frac{1}{9M}\le\wstar<1=\wqc .
\]
\end{theorem}

The three values refer, respectively, to classical, finite-dimensional tensor-product and commuting-operator strategies. They are defined in Section~\ref{sec:values}. The integer $M$ is the sum of the lengths of a finite set of ordered words. Its definition involves only bounded enumeration, free reduction, cyclic reduction and literal comparison. Section~\ref{sec:scale} proves $M\ge 2^{278}$ by exhibiting an injectively parametrized subfamily that survives all the reductions.

Our first general result concerns the passage from long words to rows of weight three. Suppose $K$ is presented by involutions and a central sign, with relations specifying ordered products of letters up to that sign. Theorem~\ref{th:wheel} embeds $K$ into its wheel presentation by extending the action
\[
 g\cdot(x,y)=(x,gy)\qquad ((x,y)\in K\times K).
\]
The only restriction on the boundary words is that their lengths be at least two. The model also works in finite quotients. It follows that every finite-index normal subgroup of $K$ is the intersection of $K$ with a finite-index normal subgroup of the solution group. In another direction, the same presentation lets us restrict approximate representations with a loss linear in the length of the boundary word.

The second general result concerns the representations that see the sign. Let $p_j$ be the probability that a sampled incidence lies in column $j$. If $\pi(J)=-I$ on a nonzero Hilbert space, Theorem~\ref{th:walk} gives
\begin{equation}\label{eq:introbias}
 \left\|\sum_j p_j\pi(x_j)\otimes B_j\right\|\le 2\wstar-1
\end{equation}
for arbitrary contractions $B_j$ on a second Hilbert space. The tensor product here is spatial. The bound holds for a single choice of the weights and for all dimensions of both spaces. The operators $B_j$ need satisfy none of the relations of $\Gamma$. Taking conjugate operators gives a bound on the average of conjugations, and optimizing over the coefficients gives a trace-norm inequality.

\subsection{The construction in outline}
The algebraic part has three steps. First, a subgroup $H<G$ is carried properly into itself by conjugation with an element $t$. For a suitable $h\in H$, the element $k=t^{-1}ht$ lies outside $H$. It therefore has distinct images in the two copies of $G$ inside $G*_H G$. In every tracial matrix ultraproduct the two images coincide. The reason is that conjugation by the image of $t$ normalizes the relative commutant of the image of $H$.

Second, the difference word $v$ formed from these two copies of $k$ has infinite order. On the subgroup $\langle v\rangle\times\langle j\rangle\cong\Z\times C_2$, the assignment $v\mapsto vj$, $j\mapsto j$ is an automorphism. Adjoining a stable letter that implements it turns the obstruction at $v$ into one at a central involution $j$.

Third, we write each source generator as the square of a product of two involutions. The permutation argument then places the resulting presentation inside a solution group. All these steps preserve the element to be detected. On the approximation side we only restrict homomorphisms, so there is no extension problem for representations into matrix ultraproducts.

\subsection{Earlier work and scope}
Slofstra's embedding theorem \cite{S} realizes finitely presented groups with a distinguished involution inside solution groups. The wagon-wheel step of that proof uses pictures and a condition on the adjacencies of letters occurring with odd multiplicity. The two-coordinate action below applies to the specified wheel directly. In particular, the input to the wheel construction need not first be replaced by a collegial presentation. We use Slofstra's involution substitution for generators of unrestricted order.

The analytic input comes from the centralizer problem studied by Thom \cite{Th} and the internality theorem of Alekseev, Liu and Thom \cite{ALT}. We use Thom's normalization theorem for the short proof in Section~\ref{sec:source}. Section~\ref{sec:comparison} gives a second proof of the step from nested matrix algebras to normalization. It keeps the conditional centering of \cite[Theorem~4.2]{Th} and compares the two projection errors by averaging over unitary groups. The estimates hold before passage to an ultraproduct.

Gao, Yu and Zhi \cite[Theorem~1.2]{GYZ} have already given an explicit binary system separating the two operator models, together with a Lean verification. The use of a double, a central involution and the relative-unitary argument below has close precedents in their work. Their system has $1\,417\,152$ rows, and their quantitative lower bound on the gap concerns that system. Our interest here is in the embedding mechanism, the finite-matrix comparison and the operator estimates for the resulting generators. The presentation we use is considerably larger.

The equivalences connecting the central sign to the two operator models are due to Cleve, Liu and Slofstra \cite{CLS} and Slofstra and Vidick \cite{SV}. Our proof of \eqref{eq:introbias} uses finite compressions of row spectral measures. It is a concrete application of the relation between tensor values and minimal tensor norms described by Palazuelos and Vidick \cite[Lemma~4.1]{PV}.

\section{A permutation model for the wheel presentation}\label{sec:wheel}

\subsection{Boundary words and rows}
Let $Z$ be an alphabet. For each $q$ in an index set $\W$ fix an ordered word
$z_{q,0}\cdots z_{q,\ell_q-1}$ in $Z$ and a parity $p_q\in\{0,1\}$. Assume $\ell_q\ge2$. Consider
\[
 K=\left\langle Z,j\ \middle|\
 \begin{array}{l}
 z^2=j^2=[z,j]=1\quad(z\in Z),\\
 z_{q,0}\cdots z_{q,\ell_q-1}=j^{p_q}\quad(q\in\W)
 \end{array}\right\rangle .
\]
The central letter $j$ is separate from $Z$. The construction below also works if $j$ represents the identity.

For one word suppress $q$, put $\ell=\ell_q$, and read subscripts modulo $\ell$. Introduce four new columns $\alpha_i,\beta_i,\gamma_i,\delta_i$ at each position. Put $\epsilon_i=p_q\one_{\{i=0\}}$. The three rows at position $i$, written multiplicatively, are
\begin{equation}\label{eq:rows}
 \begin{aligned}
 z_i\alpha_i\beta_i&=J^{\epsilon_i},\\
 \alpha_{i+1}\beta_i\gamma_i&=1,\\
 \gamma_i\delta_i\delta_{i+1}&=1 .
 \end{aligned}
\end{equation}
Each row includes the commutations of \eqref{eq:solution}. An occurrence of an old letter always uses the column for that letter. Each new column is specified by its type, word and position. Denote the solution group by $\Gamma_{\W}$. The lower bound on $\ell$ is needed to keep $\delta_i$ and $\delta_{i+1}$ distinct as columns. We can in fact place the exponents $\epsilon_i$ arbitrarily, provided their sum modulo two is $p_q$.

\begin{theorem}\label{th:wheel}
The assignment $\iota(j)=J$, $\iota(z)=z$ defines an embedding $\iota\colon K\to\Gamma_{\W}$. More generally, for every surjection $f\colon K\to F$ there is a homomorphism
\[
 \Psi_f\colon\Gamma_{\W}\longrightarrow\Sym(F\times F),
 \qquad \Psi_f(\iota(g))(x,y)=(x,f(g)y).
\]
\end{theorem}

\begin{proof}
We first recover the boundary relation. The first row gives
$z_i=J^{\epsilon_i}\alpha_i\beta_i$, using $\alpha_i\beta_i=\beta_i\alpha_i$. The second gives $\beta_i=\gamma_i\alpha_{i+1}$. Thus
\[
 z_i=J^{\epsilon_i}\alpha_i\gamma_i\alpha_{i+1}.
\]
In the ordered product the internal $\alpha$'s cancel consecutively, leaving
\[
 z_0\cdots z_{\ell-1}
   =J^{p_q}\alpha_0(\gamma_0\cdots\gamma_{\ell-1})\alpha_0.
\]
The third row gives $\gamma_i=\delta_i\delta_{i+1}$, so the parenthesized product is one. This proves that $\iota$ is well defined. No interchange of letters from different rows was used.

For the extension, write $c=f(j)$. The element $c$ is central in $F$. For $a,g\in F$ define maps of $F\times F$ by
\[
 \begin{aligned}
 L_g(x,y)&=(x,gy),\\
 A_a(x,y)&=(ax^{-1}a,y),\\
 D_a(x,y)&=(ax^{-1}a,a^{-1}xy).
 \end{aligned}
\]
The first coordinate of both $A_a$ and $D_a$ is the involution $x\mapsto ax^{-1}a$. On applying $D_a$ twice, the extra factor on the second coordinate is
$a^{-1}(ax^{-1}a)a^{-1}x=1$. Thus $A_a,D_a$ are involutions, and $L_c$ commutes with all the displayed maps.

Compose from right to left. Direct multiplication gives
\begin{equation}\label{eq:pair}
 D_aD_b(x,y)=(ab^{-1}xb^{-1}a,a^{-1}by)
             = A_a L_{a^{-1}b} A_b(x,y).
\end{equation}
When $b=ah$ and $h^2=1$, both $D_aD_b$ and $D_bD_a$ send $(x,y)$ to $(aha^{-1}xh,hy)$. Thus the two $D$'s commute at adjacent points of any path with involutory increments.

Put $h_i=c^{\epsilon_i}f(z_i)$, where $f(z_i)$ denotes the original letter's image. The boundary relation implies
\[
 h_i^2=1,\qquad h_0\cdots h_{\ell-1}=1 .
\]
Define $a_0=1$ and $a_{i+1}=a_ih_i$. In particular $a_\ell=a_0$. Set $\Psi_f(J)=L_c$ and $\Psi_f(z)=L_{f(z)}$ for the old columns. At position $i$, abbreviate $a=a_i$, $b=a_{i+1}$ and $h=h_i$, and set
\[
 \alpha_i\longmapsto A_a,\quad
 \beta_i\longmapsto L_hA_a,\quad
 \gamma_i\longmapsto D_aD_b,\quad
 \delta_i\longmapsto D_a .
\]
These are involutions. The first product in \eqref{eq:rows} is $L_{f(z_i)h_i}=L_c^{\epsilon_i}$. For the second, \eqref{eq:pair} gives $A_b L_h A_a=D_bD_a$, which cancels $D_aD_b$. The last product is $(D_aD_b)^2=1$.

It remains to justify the row commutations. If $u,v,w$ square to one and $uvw$ is a central element of square one, then $uv=(uvw)w$ squares to one. Thus $uv=vu$, and cyclic rotation gives the other two pairs. This verifies all relations. The auxiliary choices were made separately for each word, while the old letters act by the same translations on every wheel. Taking $F=K$ and $f=\id$ proves injectivity, since evaluation of $L_g$ at $(1,1)$ recovers $g$.
\end{proof}

\begin{remark}\label{rem:noncol}
In the terminology of \cite[Definition~4.6]{S}, a letter occurring an odd number of times in some relation of a collegial presentation can only be adjacent to letters occurring evenly in every relation. For example, the single word $abcd$ on four distinct involutory letters with parity zero violates this condition. In the group it presents, $a$ and $b$ need not commute. Indeed, send $a,c$ to $(12)$, $b$ to $(23)$ and $d$ to $(13)$ in the symmetric group on three letters. The product is one. Theorem~\ref{th:wheel} shows that the row commutations imposed by this particular wheel do not force $a$ and $b$ to commute. The statement concerns the wheel of the given word, before any change of presentation.
\end{remark}

\subsection{Finite quotients and profinite topology}

Write $\operatorname{Res}_{\rm fin}(L)$ for the intersection of the kernels of all homomorphisms from $L$ to finite groups. The profinite topology has the finite-index normal subgroups as a neighbourhood basis at the identity, whether or not the topology is Hausdorff.

\begin{corollary}\label{cor:finite}
For each $N\lhd K$ of index $m<\infty$ there is a normal subgroup $N'\lhd\Gamma_{\W}$ of index at most $(m^2)!$ with $\iota^{-1}(N')=N$. In particular the induced topology on $K$ is its full profinite topology and
\[
 \iota^{-1}\bigl(\operatorname{Res}_{\rm fin}(\Gamma_{\W})\bigr)
    =\operatorname{Res}_{\rm fin}(K).
\]
\end{corollary}
\begin{proof}
Apply the theorem to $F=K/N$ and let $N'=\ker\Psi_f$. The restriction is the translation action on the second coordinate, which is faithful on $F$. In the other direction any finite quotient of $\Gamma_{\W}$ restricts to a homomorphism into a finite group. These two observations give both assertions.
\end{proof}

\subsection{Replacing the generators of a general presentation}

\begin{corollary}\label{cor:source}
Let $Q=\langle S\mid\R\rangle$ be finitely presented and let a letter $j$ represent a central element of order two. There is an explicit binary system with three variables per equation and one inhomogeneous row whose solution group contains $Q$, carrying $j$ to $J$. The resulting inclusion induces the full profinite topology on $Q$.
\end{corollary}

\begin{proof}
For each $g\in S$ introduce $z_{g,0},z_{g,1}$ and put
\[
 \theta(g)=(z_{g,0}z_{g,1})^2.
\]
Extend $\theta$ from the free group on $S$ by substitution. Form the involutory presentation $K$ on the new letters and a central sign $j_K$ with relations $\theta(r)=1$ for $r\in\R$ and $\theta(j)=j_K$. Here and below every new letter has square one and commutes with $j_K$.

We recall the argument for the involution substitution of \cite[Proposition~4.3]{S}, keeping track of quotients. Process the source elements in turn. If the next element $g$ has order $m$, choose a dihedral group generated by two reflections $a,b$ such that $ab$ has order $2m$, using the infinite dihedral group when $m=\infty$. Identify $g$ with $(ab)^2$. There are two possibilities for the simultaneous identification of $j$.
\begin{itemize}
\item If $j\notin\langle g\rangle$, amalgamate along $\langle g,j\rangle$ with the dihedral group times a separate group of order two carrying $j$.
\item If $j\in\langle g\rangle$, then $m$ is even and $j=g^{m/2}$. Amalgamate along $\langle g\rangle$. The image of $j$ is the central half-turn $(ab)^m$.
\end{itemize}
In both cases the old group embeds by the normal form theorem, and $j$ remains central. The finite-order relation $(ab)^{2m}=1$ already follows from $g^m=1$ when applicable. Thus eliminating the source letters gives the displayed substitution. Knowing the orders of the elements is necessary only for this proof of injectivity. No order computation enters the construction.

To treat a finite quotient, start instead with its image $F$. When the image of $j$ is nontrivial, perform the same identifications with finite dihedral groups. When it is trivial, simply amalgamate along the cyclic subgroup generated by the image of $g$. Each step can be realized inside a finite group while retaining the previous finite group faithfully. Indeed, for finite groups $B_1,B_2$ with common subgroup $C$, take copies of their regular actions on sets of the same cardinality, for instance $|B_1||B_2|$. The restricted $C$-sets are free with the same number of orbits. Identify them by a $C$-equivariant bijection. The two faithful permutation images now agree on $C$. A sign central in both images is central in the group they generate. Repeating finitely many times gives a finite image of $K$ restricting to the prescribed quotient of $Q$ followed by an injection.

Finally freely reduce each relator, trim inverse pairs at its ends until cyclically reduced, and discard empty words. The normal closure is unchanged. Spell a positive letter $g$ by the block $z_{g,0}z_{g,1}z_{g,0}z_{g,1}$ and a negative letter by the reversed block. Let $\spw$ denote this spelling. Use the distinct resulting ordered words with parity zero and the single block for $j$ with parity one. These relations present $K$ since the new generators are involutions. All lengths are at least four. Apply Theorem~\ref{th:wheel} and Corollary~\ref{cor:finite}.
\end{proof}

\section{Restriction of matrix approximations}\label{sec:transfer}

The permutation construction puts the source inside the solution group. To transport a failure of approximation in the same direction, we need to pull approximate representations back to the source. This section records the quantitative form of that restriction. All matrix errors in Sections~\ref{sec:transfer}--\ref{sec:comparison} use normalized trace.

\subsection{A distinguished word}
Let $\mathcal P=\langle S\mid\R\rangle$ be a finite presentation. A tuple of unitaries determines a homomorphism $\varphi$ from the free group on $S$ to $U(d)$. Define
\[
 \operatorname{def}_{\mathcal P}(\varphi)=
 \max_{r\in\R}\|\varphi(r)-I\|_{2,d},\qquad
 m_{\mathcal P,w}(\eta)=
 \sup_{\substack{d\ge1\\\operatorname{def}_{\mathcal P}(\varphi)\le\eta}}
       \|\varphi(w)-I\|_{2,d}.
\]
The all-identity tuple is admissible. The modulus $m_{\mathcal P,w}$ is nondecreasing and bounded by two. The assertion that it tends to zero as $\eta\downarrow0$ refers to all dimensions at once.

\begin{lemma}\label{lem:modulus}
For a word $w$, the following conditions are equivalent.
\begin{enumerate}
\item $\lim_{\eta\downarrow0}m_{\mathcal P,w}(\eta)=0$.
\item Every homomorphism of the presented group to $U(\M)$ sends the class of $w$ to the identity, for every tracial matrix ultraproduct $\M$.
\end{enumerate}
\end{lemma}
\begin{proof}
If the first condition fails, choose tuples with defects at most $1/n$ and with the distance of $w$ from the identity bounded below by a fixed positive constant. Taking classes of their generators in any free tracial ultraproduct produces a homomorphism contradicting the second condition.

Conversely, lift the image of each generator to a sequence of unitaries. To justify the lift, if a bounded matrix sequence represents a unitary, replace the singular values of each term $Y$ by one, keeping its left and right singular bases. The resulting unitary $V$ satisfies
\[
 \|Y-V\|_{2,d}^2=\frac1d\sum_i(s_i-1)^2
 \le\frac1d\sum_i(s_i^2-1)^2=\|Y^*Y-I\|_{2,d}^2 .
\]
The right hand side tends to zero along the ultrafilter. The finitely many relator errors of the lifted tuples tend to zero simultaneously. The first condition now forces the same conclusion for $w$.
\end{proof}

The lemma also explains why merely classifying exact matrix representations would leave a gap. Such a classification concerns $m_{\mathcal P,w}(0)$, whereas the obstruction requires its right limit at zero.

\subsection{An estimate on a single wheel}
For a fixed tuple we write $u\simeq_c v$ when its evaluations of $u$ and $v$ differ by at most $c\eta$ in normalized $2$-norm. Multiplication on either side by the same unitary and taking inverses preserve this relation. Errors add under successive replacements. Use the row orders in \eqref{eq:rows} as the defining orders of the row relators. For the estimates below the parity is placed at position zero.

\begin{lemma}\label{lem:wheelerror}
Suppose the tuple has defect at most $\eta$ for the wheel presentation, including the square and commutator relations. For a word of length $\ell$ and parity $p$,
\[
 z_0\cdots z_{\ell-1}\simeq_{6\ell} J^p .
\]
\end{lemma}
\begin{proof}
Commuting the last two factors in the first row once gives
$z_i\beta_i\alpha_i\simeq_2 J^{\epsilon_i}$, hence
\[
 z_i\simeq_2 J^{\epsilon_i}\alpha_i^{-1}\beta_i^{-1}.
\]
Cyclically rotating a product close to the identity preserves its error. From the second row, $\beta_i^{-1}\simeq_1\gamma_i\alpha_{i+1}$. The last row and two square relations give
\[
 \gamma_i\simeq_1\gamma_i^{-1}
 \simeq_1\delta_i\delta_{i+1}
 \simeq_1\delta_i^{-1}\delta_{i+1}.
\]
Writing $b_i'=\delta_i\alpha_i$, we obtain
\[
 z_i\simeq_6 J^{\epsilon_i}(b_i')^{-1}b_{i+1}' .
\]
The right sides telescope exactly in their given order. Since the sign, if present, is the first factor, no approximate centrality estimate is needed in this last multiplication.
\end{proof}

\begin{proposition}\label{prop:transport}
For the construction of Corollary~\ref{cor:source}, set
$L_0=\max(1,\max_{r\in\R}|\crw(r)|)$, where $\crw$ denotes cyclic reduction after free reduction. Write $\mathcal P_Q$ for the source presentation and $\mathcal P_\Gamma$ for the output with the indicated row orders. Then
\begin{equation}\label{eq:transport}
 m_{\mathcal P_\Gamma,J}(\eta)
 \le 24\eta+m_{\mathcal P_Q,j}(28L_0\eta).
\end{equation}
\end{proposition}
\begin{proof}
Given a tuple for the output, assign to each source generator $g$ the unitary $(z_{g,0}z_{g,1})^2$. Evaluate negative letters by genuine inverses. Replacing a negative letter by the reversed positive block incurs error at most $4\eta$, since each constituent is within $\eta$ of its inverse. A cyclically reduced source relator of length $l>0$ corresponds to a wheel of length $4l$. Lemma~\ref{lem:wheelerror} bounds the error of the spelled word by $24l\eta$. The total error is at most $28l\eta$. Removing a conjugating prefix and freely cancelling are exact operations for evaluating the distance from the identity. Empty reductions contribute zero.

The sign word $\theta(j)$ uses only positive letters. The odd wheel therefore places it within $24\eta$ of $J$. Applying the source modulus to the assigned tuple and using the triangle inequality proves \eqref{eq:transport}.
\end{proof}

Changing the order of a triple costs at most three additional commutator errors. In particular the vanishing of the modulus is independent of the order convention. The distinction is relevant for a numerical constant, since row order disappears in the abstract group but is visible in an approximate representation.

\subsection{The two directions of the argument}
For later reference, put
\[
 R_{\rm mat}(L)=\bigcap_{\M,\pi}\ker(\pi\colon L\to U(\M)).
\]
For the inclusion $Q\hookrightarrow\Gamma$ we have proved
\[
 Q\cap\operatorname{Res}_{\rm fin}(\Gamma)=\operatorname{Res}_{\rm fin}(Q),
 \qquad R_{\rm mat}(Q)\subseteq Q\cap R_{\rm mat}(\Gamma).
\]
The first assertion used an extension of finite images. The second follows by restriction and has the quantitative refinement \eqref{eq:transport} at the sign. We will use only this direction for tracial matrix ultraproducts.

\section{A central element in the matrix radical}\label{sec:source}

\subsection{A polynomial subring and a Laurent monomial}
Let
\[
 R_+=\F_2[X_1,X_2,X_3],\qquad
 R=\F_2[X_1^{\pm1},X_2^{\pm1},X_3^{\pm1}].
\]
For a unital associative ring $S$ we use the Steinberg group $\St_n(S)$ with generators $e_{ij}(f)$ for $f\in S$ and $i\ne j$. Our conventions are
\begin{equation}\label{eq:stein}
 \begin{aligned}
 e_{ij}(f)e_{ij}(g)&=e_{ij}(f+g),\\
 [e_{ij}(f),e_{jk}(g)]&=e_{ik}(fg) &&(i,j,k\text{ distinct}),\\
 [e_{ij}(f),e_{kl}(g)]&=1 &&(j\ne k,\ i\ne l).
 \end{aligned}
\end{equation}
We will use the elementary matrix image $e_{ij}(f)\mapsto I+fE_{ij}$ to disprove a subgroup membership.

For $w\in\Z^3$ write $X^w=X_1^{w_1}X_2^{w_2}X_3^{w_3}$. The rule $X^w\mapsto X^{Bw}$ defines a ring automorphism for $B\in\SL_3(\Z)$. Acting on the coefficients in \eqref{eq:stein} defines an action of $\SL_3(\Z)$ on $\St_4(R)$. Put
\[
 G=\St_4(R)\rtimes\SL_3(\Z),\qquad
 H=\operatorname{im}\bigl(\St_4(R_+)\longrightarrow\St_4(R)\bigr)\le G .
\]
In particular an assertion about $H$ will not require the displayed change-of-rings map to be injective.

For $H<G$, write $P_H=\{g\in G:gHg^{-1}\subseteq H\}$. Following \cite{Th}, we call $H$ \emph{infranormal} if the semigroup $P_H$ generates $G$ as a group. This allows the use of inverses in the generating process even when the inverse of an element of $P_H$ lies outside $P_H$.

\begin{lemma}\label{lem:pair}
The groups $H$ and $G$ have property {\rm(T)}. The six transvections $t_{ab}=I+E_{ab}$, $1\le a\ne b\le3$, belong to $P_H$ and together with $H$ generate $G$. Moreover, for
\[
 t=t_{12},\qquad h=e_{12}(X_2),\qquad k=t^{-1}ht
\]
one has $h\in H$ and $k\notin H$.
\end{lemma}
\begin{proof}
By Ershov and Jaikin-Zapirain \cite[Theorem~6.2]{EJ}, $\St_n(S)$ has property (T) for $n\ge3$ and $S$ a finitely generated unital associative ring. This applies to $\St_4(R_+)$, $\St_4(R)$ and $\St_3(\Z)$. Passing to quotients gives the assertion for $H$ and for $\SL_3(\Z)$. Stability under group extensions gives it for $G$.

Conjugation by $t_{ab}$ sends $X_b$ to $X_aX_b$ and fixes the other polynomial variables, so $t_{ab}\in P_H$. The transvections generate $\SL_3(\Z)$ by integer elementary reduction. To check that they supply all missing coefficients, let $w\ne0$ and write $w=mu$, with $m>0$ and $u$ primitive. Complete $u$ to an oriented integral basis and let $B$ be the matrix with these basis vectors as columns. Then
\[
 e_{ij}(X^w)=B e_{ij}(X_1^m)B^{-1}
\]
in $G$, identifying each factor with its canonical copy. Constant roots already lie in $H$, and additivity deals with every Laurent polynomial. This proves generation.

Finally $k=e_{12}(X_1^{-1}X_2)$. Under the elementary matrix map its $(1,2)$-entry is outside $R_+$, whereas every element of $H$ maps to a matrix over $R_+$. It follows in particular that $tHt^{-1}$ is properly contained in $H$.
\end{proof}

\subsection{The analytic input}
For $\rho\colon G\to U(\M)$ put
\[
 A=\rho(H)'\cap\M,\qquad D=\rho(G)'\cap\M .
\]
Both are finite von Neumann algebras with the trace inherited from $\M$. For $t\in P_H$, conjugation immediately gives $\rho(t)^* A\rho(t)\subseteq A$. The reverse inclusion is the crucial assertion.

\begin{proposition}[Normalization]\label{prop:norm}
If $H<G$ are Kazhdan groups and $H$ is infranormal, then
\begin{equation}\label{eq:norm}
 \rho(g) A\rho(g)^*=A\qquad (g\in G)
\end{equation}
for every homomorphism $\rho\colon G\to U(\M)$.
\end{proposition}
\begin{proof}
This follows from \cite[Theorem~B]{ALT} and \cite[Theorem~1.2]{Th}. We explain the hypotheses since the argument requires arbitrary homomorphisms, including those with large kernels. For $L=H$ or $G$, let $C=\rho(L)'\cap\M$. Conjugation gives a unitary representation of $L$ on $L^2(\M)$. Its invariant space is $L^2(C)$. Indeed, the closed convex hull of the orbit of a bounded vector $x\in\M$ has a unique vector of least $2$-norm, equal to the orthogonal projection onto the invariant space. The orbit and its convex hull have operator norm bounded by $\|x\|$. This ball is closed in $2$-norm, so the projection belongs to $C$. Density gives the assertion for all vectors.

Choose a finite generating tuple of $L$ containing a Kazhdan set, and let $u_1,\ldots,u_f$ be its images. Applying the Kazhdan inequality to the orthogonal complement of $L^2(C)$ gives a constant $\kappa>0$ such that
\[
 \frac1{4f}\sum_{a=1}^f\|u_ax-xu_a\|_2^2
 \ge\kappa\|x-E_C(x)\|_2^2,\qquad x\in\M ,
\]
where $E_C$ is the trace-preserving conditional expectation. By \cite[Theorem~B]{ALT}, $C$ is internal, that is, it is represented by a sequence of unital matrix subalgebras. This supplies the centralizer hypothesis in \cite[Theorem~1.2]{Th}, which yields \eqref{eq:norm}.
\end{proof}

For orientation, one can see the direction of this conclusion without analysis in a finite quotient $q\colon G\to F$. If $t\in P_H$ then $q(t)q(H)q(t)^{-1}\subseteq q(H)$, and the two finite groups have the same order. In a tracial matrix ultraproduct the images of $H$ need not be finite, and a representing sequence for $\rho$ need not consist of homomorphisms. Section~\ref{sec:comparison} gives a matrix argument for the equality step after a simultaneous choice of nested representatives.

\subsection{The double}
Let $P=G*_HG$ with the two inclusions $i_0,i_1$. There is a useful consequence of normalization for any subgroup of the form $t^{-1}Ht$, not just for the element in Lemma~\ref{lem:pair}.

\begin{lemma}\label{prop:double}
Suppose \eqref{eq:norm} holds for every $\rho$ and let $t\in P_H$. In every homomorphism $\pi\colon P\to U(\M)$ the two copies agree on $t^{-1}Ht$. For $k\in t^{-1}Ht\setminus H$, the element
\[
 v=i_1(k)i_0(k)^{-1}
\]
has infinite order and belongs to $R_{\rm mat}(P)$.
\end{lemma}
\begin{proof}
Write $\rho_a=\pi i_a$. Put $u=\rho_1(t)^{-1}\rho_0(t)$. For each $x\in H$,
\[
 u\rho_0(x)u^{-1}
 =\rho_1(t)^{-1}\rho_0(txt^{-1})\rho_1(t)
 =\rho_1(x)=\rho_0(x),
\]
where the middle equality uses $txt^{-1}\in H$. Hence $u\in A=\rho_0(H)'\cap\M$. By \eqref{eq:norm}, $\rho_0(t)u\rho_0(t)^{-1}$ also belongs to $A$. Consequently $u$ commutes with $\rho_0(t^{-1}ht)$ for every $h\in H$. Thus
\[
 \rho_1(t^{-1}ht)=u\rho_0(t^{-1}ht)u^{-1}
                  =\rho_0(t^{-1}ht).
\]
This is the relative-unitary argument used in \cite{GYZ}. For $k\notin H$ every positive power of $v$ has a reduced normal form with twice as many syllables as the exponent, because the last and first syllables belong to different factors. This proves the infinite-order assertion.
\end{proof}

\subsection{From an infinite-order word to a sign}
Use $k$ from Lemma~\ref{lem:pair}. In $P\times C_2$ let $j$ generate the second factor. On $\langle v,j\rangle\cong\Z\times C_2$ consider the automorphism
\[
 (n,\epsilon)\longmapsto(n,\epsilon+n\bmod 2).
\]
Its square is the identity. Form the HNN extension
\begin{equation}\label{eq:hnn}
 Q=\langle P\times C_2,s\mid s^{-1}vs=vj,\quad s^{-1}js=j\rangle .
\end{equation}
The two maps of the associated subgroup are the inclusion and its composite with this automorphism. Britton's lemma therefore embeds the base. In particular $j$ has order two in $Q$, and it is central since the stable letter fixes it.

\begin{proposition}\label{prop:sign}
The element $j$ belongs to $R_{\rm mat}(Q)$. In the finite presentation specified in Section~\ref{sec:literal}, the modulus of $j$ tends to zero.
\end{proposition}
\begin{proof}
Restriction to $P$ kills $v$ by Lemma~\ref{prop:double}, so the first relation of \eqref{eq:hnn} kills $j$. Apply Lemma~\ref{lem:modulus}. At the level of matrix tuples this last implication has the elementary estimate
\[
 \|J_0-I\|_{2,d}\le 2\|V-I\|_{2,d}+\eta
\]
whenever $S,V,J_0$ are unitaries with $\|S^{-1}VS-VJ_0\|_{2,d}\le\eta$. Indeed, insert $S^{-1}VS$ and $I$ between $VJ_0$ and $V$.
\end{proof}

\section{Comparing two conditional expectations}\label{sec:comparison}

We give a finite-dimensional estimate that recovers the equality step in Proposition~\ref{prop:norm}. The issue can already be posed for two isomorphic subalgebras of a matrix algebra. If one unit ball lies close to the other in normalized $2$-norm, what controls the reverse distance? An estimate uniform in dimension must take account of the multiplicities of the simple summands. We use the ratios and the conditional centering from \cite[Theorem~4.2]{Th}. The calculation below compares the two orthogonal projections by a common array of inner products.

\subsection{Averaged errors}
Let $A,B$ be unital $*$-subalgebras of $M_d(\C)$, let $\tau=\tr_d$, and write $E_A,E_B$ for trace-preserving expectations. All unitary groups carry Haar probability measure. Define
\[
 F(B,A)=\int_{U(B)}\|b-E_A b\|_2^2\,db .
\]
The order of the arguments is significant. The following bound allows us to work with the average even when the desired conclusion is uniform on the unit ball.

\begin{lemma}\label{lem:haar}
For any such $A,B$,
\[
 F(A,B)\le \sup_{x\in A,\ \|x\|\le1}\|x-E_Bx\|_2^2
 \le 2F(A,B).
\]
\end{lemma}
\begin{proof}
Only the last inequality needs proof. Haar averaging conjugation by $U(B')$ gives the orthogonal projection onto $B''=B$. Expanding the square yields
\[
 \|x-E_Bx\|_2^2=\frac12\int_{U(B')}\|xv-vx\|_2^2\,dv .
\]
Averaging also over $x\in U(A)$ and interchanging the two integrals gives
\[
 F(A,B)=\int_{U(B')}\|v-E_{A'}v\|_2^2\,dv .
\]
For an arbitrary contraction $x\in A$ the commutator with $v$ is the commutator with $v-E_{A'}v$ and has $2$-norm at most $2\|v-E_{A'}v\|_2$. Substitute this in the first identity.
\end{proof}

\subsection{Reciprocity on simple summands}
Suppose now that $B=U^*AU$. Choose a block decomposition
\[
 A=\bigoplus_i(M_{r_i}(\C)\otimes I_{s_i}),\qquad
 a_i=\frac{r_i}{s_i}.
\]
Let $P_i$ denote the corresponding central projections and $Q_j=U^*P_jU$. In block $i$ write $V_{i,\alpha}$ for its matrix units divided by $\sqrt{r_i}$, where $\alpha$ indexes the $r_i^2$ ordered pairs. Put $W_{j,\nu}=U^*V_{j,\nu}U$. Thus
\[
 \sum_\alpha V_{i,\alpha}V_{i,\alpha}^*=P_i,\qquad
 \operatorname{Tr}(V_{i,\alpha}^*V_{i,\alpha'})=a_i^{-1}\one_{\{\alpha=\alpha'\}} .
\]
Use the ordinary trace in the coefficient of the orthogonal projection:
\begin{equation}\label{eq:project}
 P_i E_A(Y)=a_i\sum_\alpha
       \operatorname{Tr}(V_{i,\alpha}^*Y)V_{i,\alpha}.
\end{equation}
The common normalization of the two inner products cancels here. Define real arrays
\begin{align*}
 w_{ij}&=\tau(P_iQ_j),\\
 u_{ij}&=\sum_\nu\|P_i E_A(W_{j,\nu})\|_2^2,\\
 v_{ij}&=\sum_\alpha\|Q_j E_B(V_{i,\alpha})\|_2^2 .
\end{align*}
The central projections of the two algebras need not commute. Nevertheless $w_{ij}=\tau(Q_jP_iQ_j)\ge0$, and its marginals are $\tau(P_i)$ and $\tau(Q_j)$.

\begin{lemma}\label{lem:recip}
The arrays satisfy
\[
 0\le u_{ij},v_{ij}\le w_{ij},\qquad
 a_j u_{ij}=a_i v_{ij}.
\]
Moreover,
\[
 F(B,A)=\sum_{i,j}(w_{ij}-u_{ij}),\qquad
 F(A,B)=\sum_{i,j}(w_{ij}-v_{ij}).
\]
\end{lemma}
\begin{proof}
Since $P_i E_A(Y)=E_A(P_iY)$, contractivity of orthogonal projection gives
\[
 u_{ij}\le\sum_\nu\|P_iW_{j,\nu}\|_2^2=\tau(P_iQ_j).
\]
The argument for $v_{ij}$ is symmetric. Formula~\eqref{eq:project} and its analogue for $B$ give
\[
 \frac{u_{ij}}{a_i}=\frac1d\sum_{\alpha,\nu}
 |\operatorname{Tr}(V_{i,\alpha}^*W_{j,\nu})|^2
 =\frac{v_{ij}}{a_j}.
\]

To identify the sums, write a Haar unitary in $B$ blockwise. The scalar coefficients in the $W$-basis have mean zero and covariance the identity. In fact the entries of a Haar unitary in $U(r_j)$ have second moments $1/r_j$ and distinct entries are orthogonal by invariance under diagonal unitaries on both sides. The normalization of $W$ cancels $1/r_j$, and distinct blocks are independent. Hence
\[
 \int_{U(B)}\|E_A b\|_2^2\,db
   =\sum_{j,\nu}\|E_A(W_{j,\nu})\|_2^2=\sum_{i,j}u_{ij}.
\]
Subtract from $\int\|b\|_2^2\,db=1=\sum_{i,j}w_{ij}$ and interchange the two algebras for the other equality.
\end{proof}

\subsection{One test element for all conjugations}
Let $D\subseteq A$ be a unital $*$-subalgebra, with minimal central projections $R_e$. Choose $t_e>0$ such that
\begin{equation}\label{eq:median}
 \sum_i\tau(P_iR_e)\frac{a_i}{a_i+t_e}=\frac12\tau(R_e).
\end{equation}
Indeed the left hand side is strictly decreasing from $\tau(R_e)$ to zero. Set
\[
 f_{ie}=\frac{a_i}{a_i+t_e},\qquad X=\sum_{i,e} f_{ie}P_iR_e .
\]
These products are mutually orthogonal projections summing to one, with possible zero terms. Consequently $0\le X\le1$ and $X$ commutes with $D$. Since $E_D(X)$ is central in $D$, equation~\eqref{eq:median} implies $E_D(X)=I/2$. The important point is that $X$ depends on $D\subseteq A$ alone.

\begin{proposition}\label{prop:finite}
For every $U\in U(D')$ and $B=U^*AU$, put $F=F(B,A)$ and $V=\|X-I/2\|_2^2$. Then
\begin{align}
 \|X-U^*XU\|_2^2&\le 2F,\label{eq:drift}\\
 \sup_{x\in A,\ \|x\|\le1}\|x-E_Bx\|_2^2&\le12F+24V.\label{eq:reverse}
\end{align}
\end{proposition}
\begin{proof}
Write $Y=U^*XU$. Each $R_e$ belongs to both $A$ and $B$, so it commutes with the $P_i$ and $Q_j$. Put $w_{ije}=\tau(P_iQ_jR_e)$. These numbers are nonnegative by compression, and $\sum_e w_{ije}=w_{ij}$. For a fixed triple write
\[
 f=f_{ie},\quad g=f_{je},\quad \Delta=g-f,\quad
 w=w_{ij},\quad u=u_{ij},\quad v=v_{ij}.
\]
The identity $a_j u=a_i v$ gives $u g(1-f)=v f(1-g)$. Subtract it from the corresponding expression with both $u,v$ replaced by $w$ to obtain
\begin{equation}\label{eq:flux}
 w\Delta+(w-v)f(1-g)=(w-u)g(1-f).
\end{equation}
If $\Delta\ge0$, then $w\Delta\le w-u$ and $\Delta^2\le\Delta$. If $\Delta<0$, then $\Delta^2+\Delta\le0$. Thus
\[
 w(\Delta^2+\Delta)\le 2(w-u).
\]
Multiply by $w_{ije}/w$ on the cells with $w>0$ and sum, omitting the zero cells. The linear and quadratic terms have simple interpretations:
\[
 \sum_{i,j,e} w_{ije}\Delta=\tau(Y-X)=0,\qquad
 \sum_{i,j,e} w_{ije}\Delta^2=\tau(Y^2+X^2-2XY)=\|X-Y\|_2^2 .
\]
The latter equality uses the trace property even if $X$ and $Y$ do not commute. This proves \eqref{eq:drift}.

For the reverse estimate, the scalar inequality
\[
 \tfrac16\le f(1-g)+(f-\tfrac12)^2+(g-\tfrac12)^2
\]
follows on subtracting $1/6$ from the right hand side: the remainder is $s^2-st+t^2$ with $s=f-1/3$, $t=g-2/3$. Multiply by $w-v$. By \eqref{eq:flux} the first resulting term is at most $(w-u)-w\Delta$. Bound $w-v$ by $w$ in the other two terms. Averaging with the same weights as before, the linear term vanishes again, while each squared deviation contributes $V$. We obtain
\[
 \tfrac16 F(A,B)\le F(B,A)+2V.
\]
Apply Lemma~\ref{lem:haar}.
\end{proof}

\subsection{Passage to the ultraproduct}
We spell out how the finite estimate enters the argument. Suppose $D\subseteq A\subseteq\M$ are represented by nested unital matrix algebras $D_n\subseteq A_n$. Suppose $u_1,\ldots,u_m$ have unitary representatives $U_{l,n}\in D_n'$ and satisfy
\[
 u_l^*Au_l\subseteq A,\qquad
 D=A\cap\{u_1,\ldots,u_m\}' .
\]
We claim that each inclusion is an equality. Put $B_{l,n}=U_{l,n}^* A_n U_{l,n}$. For fixed $l$,
\[
 \lim_{n\to\U}\sup_{b\in U(B_{l,n})}\|b-E_{A_n}b\|_2=0 .
\]
Otherwise choose witnessing unitaries on an ultrafilter-large set. Their class belongs to $u_l^*Au_l$ but is separated from every bounded sequence in $A_n$, a contradiction. In particular $F(B_{l,n},A_n)$ tends to zero.

Apply Proposition~\ref{prop:finite} to $D_n\subseteq A_n$, using the same $X_n$ for every $l$. By \eqref{eq:drift} its class belongs to $A$ and commutes with every $u_l$, hence belongs to $D$. Since $E_{D_n}X_n=I/2$, approximation by a sequence in $D_n$ forces $\|X_n-I/2\|_2\to_{\U}0$. Now \eqref{eq:reverse} gives the reverse inclusion: apply $E_{B_{l,n}}$ to representatives of an element of $A$, scaling by a common operator-norm bound. These expectations preserve that bound and the difference tends to zero in $2$-norm.

For Proposition~\ref{prop:norm}, take finitely many $t_l\in P_H$ which together with $H$ generate $G$, and set $u_l=\rho(t_l)$. The intersection condition is exactly the definition of $\rho(G)'\cap\M$. The simultaneous nested representatives, including the commutation with $D_n$, are supplied by \cite[Proposition~5.1]{Th} using the internality conclusion of \cite{ALT}. That proposition permits a common change of ambient dimensions by a relative error tending to zero. All the preceding estimates are made in the same corrected algebra at each index. The resulting equalities transport back under the common identification. Separate choices of coordinate models for $A$ and $D$ would not suffice.

\section{The finite presentation and its incidence matrix}\label{sec:literal}

An abstract description of $Q$ leaves several choices that affect the matrix. Even a cyclic permutation of one relator may change which words are identified at the final step. We specify the words in full, using equality of ordered lists for deduplication. The output is determined up to separate permutations of rows and columns.

\subsection{The coefficient alphabet}
Write $Y_i=X_i^{-1}$. We order the six letters as follows.
\[ T=(X_1,X_2,X_3,Y_1,Y_2,Y_3). \] For the moment regard these as six formal noncommuting letters. Let $\varepsilon$ be the empty word and $\mathcal D=\{\varepsilon\}\cup T$. The empty word is a label for the ring element $1$, so the root attached to it need not be the group identity.

Start with the $84$ generators $u_{ij,c}$ indexed by the $12$ ordered roots in $\{1,2,3,4\}$ and the seven $c\in\mathcal D$. Set $W_{ij}(c)=u_{ij,c}$ on these inputs. For a word $w$ of length at least two, split it as $w=w_1w_2$ with $|w_1|=\lfloor |w|/2\rfloor$. Choose the least $k$ different from $i,j$ and define
\begin{equation}\label{eq:binary}
 W_{ij}(w)=[W_{ik}(w_1),W_{kj}(w_2)] .
\end{equation}
Each call on the right has shorter input. When expanded, an inverse reverses the list of signed letters and changes every sign. An equation $u=w$ in the specifications below contributes the literal word $uw^{-1}$.

\subsection{Truncating the Steinberg relations}
Fix $L=650$. For nonempty words $u,v$ on $T$, impose the following relations with $|u|,|v|\le L$ and the additional restrictions in the last column. Distinct index symbols within a row designate distinct indices.
\begin{equation}\label{eq:families}
\begin{array}{cll}
 \mathrm{A}&[W_{ij}(u),W_{jk}(v)]=W_{ik}(uv) & |u|+|v|\le L\\
 \mathrm{B}&[W_{ij}(u),W_{kl}(v)]=1 & |u|+|v|\le L+3\\
 \mathrm{C}_l &[W_{ik}(u),W_{jk}(v)]=1 & |u|<L\\
 \mathrm{C}_r &[W_{ki}(u),W_{kj}(v)]=1 & |u|<L\\
 \mathrm{D}&[W_{ij}(u),W_{ij}(v)]=1 & |u|<L .
\end{array}
\end{equation}
Also use all five rows for the thirteen pairs
\[
 (\varepsilon,\varepsilon),\qquad
 (\varepsilon,c),\quad (c,\varepsilon)\quad(c\in T).
\]
The last three families impose no bound on the sum of the two lengths beyond the stated individual restrictions.

\begin{lemma}\label{lem:free}
The resulting presentation is a presentation of $\St_4(\Z\langle T\rangle)$, where $\Z\langle T\rangle$ is the free associative unital ring.
\end{lemma}
\begin{proof}
First retain temporary root symbols for all words of length at most $L$ in place of the expressions $W$. The bounded presentation in the proof of Krsti\'c and McCool \cite[\S3, pp.~178--182]{KM} uses families $\mathrm A$ through $\mathrm D$ on nonempty words. Their stabilization argument applies at rank four for $L>3|T|^3+1=649$. Their special relations with a unit coefficient are generated by those with total length at most one, precisely the thirteen pairs above.

For each temporary letter of length at least two, family $\mathrm A$ with the specified middle index equates it to a commutator of shorter letters. Induction expresses it as \eqref{eq:binary}. Substitution of these words in the temporary presentation sends every relator to one on our list. The reverse homomorphism is inclusion on the short generators. One composite fixes the short letters by definition, and the other fixes all temporary letters by the induction. This proves the claim.
\end{proof}

\subsection{Passing to the Laurent ring}
Add, for each ordered root, the nineteen relations
\begin{equation}\label{eq:ring}
 \begin{aligned}
 W_{ij}(\varepsilon)^2&=1,\\
 W_{ij}(cd)&=W_{ij}(dc) &&(c,d\in T,\ c<d),\\
 W_{ij}(X_aY_a)&=W_{ij}(\varepsilon) &&(1\le a\le3).
 \end{aligned}
\end{equation}
The first relation imposes characteristic two. After imposing commutativity, the three inverse relations make the $X_a$ invertible.

\begin{lemma}
The quotient of the group in Lemma~\ref{lem:free} by \eqref{eq:ring} is $\St_4(R)$.
\end{lemma}
\begin{proof}
Let $N$ be the normal closure of the added relators and put
\[
 I_N=\{f\in\Z\langle T\rangle:e_{ij}(f)\in N
                         \text{ for every }i\ne j\}.
\]
Root additivity makes $I_N$ an additive subgroup. For $f\in I_N$ and any coefficient $a$, take $k$ distinct from $i,j$. Then
\[
 e_{ij}(af)=[e_{ik}(a),e_{kj}(f)],\qquad
 e_{ij}(fa)=[e_{ik}(f),e_{kj}(a)]
\]
both belong to $N$. Thus $I_N$ contains the two-sided ideal $I$ generated by $2$, the commutators $cd-dc$ and the three $X_aY_a-1$. The quotient $\Z\langle T\rangle/I$ is $R$ by its universal property. Modulo $N$, the root with coefficient $f$ depends only on $f+I$. The relations \eqref{eq:stein} give a homomorphism back from $\St_4(R)$ inverse on generators to the natural quotient map. In particular no identification of a Steinberg group with its elementary matrix image is used in this step.
\end{proof}

\subsection{The integral action}
Add six letters $a_{ab}$ for $1\le a\ne b\le3$, with
\begin{equation}\label{eq:integer}
 \begin{aligned}
 [a_{ab},a_{bc}]&=a_{ac} &&(a,b,c\text{ distinct}),\\
 [a_{ab},a_{cd}]&=1 &&(b\ne c,\ a\ne d),\\
 (a_{12}a_{21}^{-1}a_{12})^4&=1 .
 \end{aligned}
\end{equation}
The middle family includes every ordered pair satisfying the restrictions, including self-pairs. In the first two families, the commutator representing $a_{ac}$ commutes with both entries. Thus
\[
 [a_{ab}^m,a_{bc}^n]=a_{ac}^{mn}\qquad(m,n\in\Z).
\]
The assignments $e_{ab}(m)\mapsto a_{ab}^m$ and $a_{ab}\mapsto e_{ab}(1)$ are inverse homomorphisms between $\St_3(\Z)$ and the group on the first two families. The last relation kills the generator of the kernel of the elementary map by \cite[Lemma~2.2(b)]{CK}. The Weyl word with the opposite signs gives the inverse fourth power. Integer elementary reduction identifies the image with $\SL_3(\Z)$.

To specify the semidirect product add the $6\cdot84$ relations
\[
 a_{ab}u_{ij,c}a_{ab}^{-1}=W_{ij}(\widehat\alpha_{ab}(c)).
\]
Here $\widehat\alpha_{ab}$ replaces $X_b$ by $X_aX_b$ and $Y_b$ by $Y_aY_b$, fixing the other inputs, including $\varepsilon$. These are the images of the seven coefficients under the action of $t_{ab}$. We have a map to $G$ sending $a_{ab}$ to $t_{ab}$. Conversely the two factor maps into the presented group intertwine the action on generators, hence on both factors. The semidirect product universal property gives the inverse. This identifies the entire $90$-generator group, which is needed when applying Proposition~\ref{prop:norm} to an arbitrary representation.

\subsection{Gluing and the final word list}
Use copies indexed by $0,1$ of all these letters and relations. For each root and each $c\in\{\varepsilon,X_1,X_2,X_3\}$ add
\[
 u^{(0)}_{ij,c}\bigl(u^{(1)}_{ij,c}\bigr)^{-1}.
\]
The corresponding $48$ roots generate $H$. Indeed one builds a monomial recursively by the chain relation, and then adds monomials in a single root subgroup. Two homomorphisms on $G$ agree on these roots if and only if they agree on $H$. Thus the resulting presentation has the universal property of $P$.

In each copy take the literal word $a_{12}^{-1}u_{12,X_2}a_{12}$ for $k$ and concatenate the copy-one word with the inverse of the copy-zero word to obtain $v$. Append $j,s$ and the words
\[
 j^2,\quad [j,g]\ (g\text{ one of the preceding }180\text{ letters}),\quad
 s^{-1}vs(vj)^{-1},\quad s^{-1}jsj^{-1}.
\]
This is the $182$-letter presentation of $Q$ in \eqref{eq:hnn}. Denote its list of relators by $\R_Q$.

\subsection{The actual system}
Let $Z$ consist of two formal letters per source generator. With the spelling convention in Corollary~\ref{cor:source} put
\[
 \W=\{(0,\spw(\crw(r))):r\in\R_Q,\ \crw(r)\ne\varnothing\}
       \ \cup\ \{(1,\spw(j))\}.
\]
We identify only equal pairs of parity and ordered word. In particular we do not identify distinct cyclic rotations. For $q=(p_q,w_q)$ put $\ell_q=|w_q|$ and $M=\sum_q\ell_q$. At each position use \eqref{eq:rows} with the sign on the first outer row. This yields $364+4M$ columns and $3M$ rows. Every letter of $\spw(j)$ is an old column, while the central element $J$ of the solution group is an additional generator, never a column.

\begin{proof}[Proof of the group assertions in Theorem~\ref{th:main}]
By Corollary~\ref{cor:source}, $Q$ embeds in $\Gamma(A,b)$ with $j$ going to $J$, so $J\ne1$. Restriction of any homomorphism to $U(\M)$ to this copy of $Q$ kills $j$ by Proposition~\ref{prop:sign}. It therefore kills $J$, which precludes an embedding. Equivalently the modulus in Lemma~\ref{lem:modulus} tends to zero, with the finite-presentation comparison given by \eqref{eq:transport}.
\end{proof}

\section{The three values of the incidence test}\label{sec:values}

We give the conventions for the operational statement of Theorem~\ref{th:main}. We also record direct arguments for the classical and commuting-operator assertions. Only the exclusion of almost perfect tensor-product strategies will require a result about approximate representations.

\subsection{Questions and answers}
For a finite binary system with nonempty rows, an incidence is a pair $(i,j)$ with $j\in S_i$. Draw a pair from a distribution $\mu$ on the incidences. The first participant receives $i$ and returns a bit string $a\in\{0,1\}^{S_i}$. The second receives $j$ and returns a bit $c$. The acceptance conditions are
\begin{equation}\label{eq:accept}
 \sum_{k\in S_i}a_k=b_i\pmod2,\qquad a_j=c.
\end{equation}
For Theorem~\ref{th:main} the distribution is uniform on the $9M$ incidences.

A classical strategy is a probability mixture of deterministic response functions. Its optimal success probability is $\omega_{\rm c}$. In the tensor-product model take any finite-dimensional complex Hilbert spaces $\mathcal H_A,\mathcal H_B$, a density matrix $\rho$ on their tensor product and positive operators with
\[
 \sum_a P_{i,a}=I_{\mathcal H_A},\qquad
 \sum_{c=0}^1 Q_{j,c}=I_{\mathcal H_B}.
\]
The conditional probabilities are
$\operatorname{Tr}(\rho(P_{i,a}\otimes Q_{j,c}))$. We write $\wstar$ for the supremum over all such choices, including all positive local dimensions. In the commuting-operator model the two families act on a common Hilbert space of arbitrary dimension, with $[P_{i,a},Q_{j,c}]=0$ for all choices of the indices. Probabilities have the form $\langle\xi,P_{i,a}Q_{j,c}\xi\rangle$ for a unit vector $\xi$. The corresponding supremum is $\wqc$.

Each row has a valid assignment. Moving an invalid outcome's positive operator to any one valid outcome preserves normalization and cannot decrease the winning probability. The same argument works for deterministic answers. Thus the values are unchanged if the first participant is required to return only valid assignments.

\subsection{A parity calculation}
For an arbitrary binary system with $N$ incidences sampled uniformly, we have
\begin{equation}\label{eq:classical}
 \omega_{\rm c}=1-\frac1N\min_{x\in\F_2^n}
              |\{i:(Ax)_i\ne b_i\}|.
\end{equation}
Indeed, fix the second participant's deterministic assignment $x$. On a satisfied row the first participant can copy it. On every other row any valid answer must disagree in at least one place, and changing one bit suffices. This determines the optimum for fixed $x$. Taking mixtures cannot improve the maximum.

In our system the odd word is $z_{j,0}z_{j,1}z_{j,0}z_{j,1}$. Sum the twelve rows of its wheel over $\F_2$. Each of these two old columns occurs twice, and every auxiliary column occurs twice, as is seen directly in \eqref{eq:rows}. The left side vanishes while the sum of the right sides is one. At least one row must fail. The zero assignment violates exactly one row, so \eqref{eq:classical} yields $\omega_{\rm c}=1-1/(9M)$. This is the same type of parity obstruction used for a different matrix in \cite[Proposition~6.5]{GYZ}.

\subsection{The sign in the regular representation}
Let $\lambda$ and $\rho_{\rm r}$ denote the commuting left and right regular representations on $\ell^2(\Gamma)$, with
\[
 \lambda(g)\delta_x=\delta_{gx},\qquad
 \rho_{\rm r}(g)\delta_x=\delta_{xg^{-1}}.
\]
Since $J\ne1$, the vector $\xi=(\delta_1-\delta_J)/\sqrt2$ is a unit vector. Centrality and the involution relations imply
\[
 \lambda(J)\xi=-\xi,\qquad
 \lambda(x_j)\xi=\rho_{\rm r}(x_j)\xi.
\]
For any self-adjoint unitary $U$, put $P_c(U)=(I+(-1)^cU)/2$. Use the projections
\[
 P_{i,a}=\prod_{k\in S_i} P_{a_k}(\lambda(x_k)),\qquad
 Q_{j,c}=P_c(\rho_{\rm r}(x_j)).
\]
The first product is a joint spectral projection. Its row product has eigenvalue $(-1)^{\sum a_k}$ on its range. On $\xi$ the same row product acts by $(-1)^{b_i}$. As it commutes with the joint projection, $P_{i,a}\xi=0$ for wrong parity. If $c\ne a_j$, then
\[
 P_{i,a}Q_{j,c}\xi=P_{i,a}P_c(\lambda(x_j))\xi=0 .
\]
Every losing outcome therefore has probability zero. This proves attainment of $\wqc=1$ and exhibits the direction of the general correspondence \cite{CLS} used here.

\subsection{The uniform gap}
If $\wstar=1$, the approximation criterion of Slofstra and Vidick \cite[Corollary~5.3]{SV} gives unitary tuples with relator errors tending to zero and with $J$ bounded away from the identity in normalized $2$-norm. The value-one criterion is independent of the choice of fully supported incidence distribution. Indeed, if $\mu,\nu$ have the same finite support, the expected losses of any fixed strategy satisfy
\[
 \min_q\frac{\nu(q)}{\mu(q)}\,\mathrm{loss}_\mu
 \le\mathrm{loss}_\nu\le
 \max_q\frac{\nu(q)}{\mu(q)}\,\mathrm{loss}_\mu .
\]
The tuples contradict Lemma~\ref{lem:modulus} and the group assertion of Theorem~\ref{th:main}. Thus there is a single $\delta>0$ such that every finite-dimensional strategy has value at most $1-\delta$. This finishes the proof of Theorem~\ref{th:main}.

One can restate the implication without ultraproducts. Given a desired accuracy at $J$, choose the source tolerance in Proposition~\ref{prop:sign} and then decrease the row tolerance using \eqref{eq:transport}. Neither choice involves the matrix dimension. This order of the quantifiers is essential when the sequence of dimensions is unbounded.

\section{Tensor coefficients and the negative central sector}\label{sec:walk}

The preceding construction gives a strict value gap for one fixed system. We now return to a general finite binary system $B$ with nonempty rows and a probability distribution $\mu$ on its incidences. Write
\[
 p_j=\sum_{i\,:\,j\in S_i}\mu(i,j),\qquad
 \beta=2\wstar(B,\mu)-1.
\]
Let $\pi$ be a unitary representation of $\Gamma(B)$ on $\mathcal H$ and put
\[
 \mathcal H_-=\ker(\pi(J)+I),\qquad U_j=\pi(x_j).
\]
Assume $\mathcal H_-\ne0$. Centrality makes this a reducing subspace for each $U_j$, and we write $V_j=U_j|_{\mathcal H_-}$. All inner products in this section are linear in their second argument. The norm on the Hilbert--Schmidt class $\hs$ now uses the ordinary trace, and $\|\cdot\|_1$ denotes the trace norm.

\subsection{An operator estimate}
\begin{theorem}\label{th:walk}
One has $0<\beta\le1$. For any Hilbert space $\mathcal K$ and any contractions $B_j$ on $\mathcal K$,
\begin{equation}\label{eq:coeff}
 \left\|\sum_j p_j V_j\otimes B_j\right\|_{\mathcal B(\mathcal H_-\otimes\mathcal K)}
 \le\beta .
\end{equation}
Equivalently, for any $X,Y\in\hs(\mathcal K,\mathcal H_-)$,
\begin{equation}\label{eq:traceclass}
 \sum_j p_j\|Y^* V_j X\|_1\le\beta\|X\|_2\|Y\|_2 .
\end{equation}
\end{theorem}

\begin{proof}
We first prove \eqref{eq:coeff} for self-adjoint contractions. Use the joint spectral projections
\[
 A_{i,a}=\prod_{k\in S_i}\frac{I+(-1)^{a_k}V_k}{2}
\]
on $\mathcal H_-$. They sum to the identity. The row product is $(-1)^{b_i}I$ on this entire space, so the projections with invalid parity vanish. For each incidence $(i,j)$, summing out all bits except $a_j$ gives
\begin{equation}\label{eq:marginal}
 \sum_{a\,:\,a_j=c} A_{i,a}=\frac{I+(-1)^c V_j}{2}.
\end{equation}
On the other factor use the two positive operators $(I\pm B_j)/2$. Multiplying out the sum over equal bits shows that the acceptance operator at this incidence is
\[
 \sum_{c=0}^1 \frac{I+(-1)^cV_j}{2}
              \otimes\frac{I+(-1)^cB_j}{2}
       =\frac{I+V_j\otimes B_j}{2}.
\]

To use the finite-dimensional supremum, take a unit vector $\xi$ in the algebraic tensor product. Choose finite-dimensional subspaces $L\subseteq\mathcal H_-$ and $N\subseteq\mathcal K$ with $\xi\in L\otimes N$. Compress every $A_{i,a}$ to $L$ and every second-factor effect to $N$. These operators remain positive and sum to the identity on their respective spaces. For each pair of effects the expectation in $\xi$ is unchanged under compression. We compress the joint projections themselves, so that the argument does not require the compressions of commuting generators to commute.

Write $T=\sum_jp_jV_j\otimes B_j$. The definition of the value now gives
\[
 \tfrac12(1+\langle\xi,T\xi\rangle)\le\wstar(B,\mu).
\]
Interchanging the two answers at every column uses $-B_j$ and gives the opposite inequality for the quadratic form. Density of finite sums of elementary tensors and self-adjointness give $\|T\|\le\beta$. Taking $\mathcal K=\C$ and setting one coefficient equal to one and all others equal to zero gives $\beta\ge p_j$ for each $j$. At least one weight is positive.

For arbitrary contractions replace $B_j$ by the self-adjoint contraction
\[
 \begin{pmatrix}0&B_j\\ B_j^*&0\end{pmatrix}
 \quad\text{on }\mathcal K\oplus\mathcal K .
\]
The resulting sum has off-diagonal blocks $T,T^*$, and hence norm $\|T\|$. This proves \eqref{eq:coeff}.

Finally identify $\mathcal H_-\otimes\overline{\mathcal K}$ isometrically with $\hs(\mathcal K,\mathcal H_-)$ by
$v\otimes\bar e\mapsto(\xi\mapsto\langle e,\xi\rangle v)$. Under this identification $V_j\otimes\overline{B_j}$ sends $X$ to $V_j X B_j^*$. Pairing with $Y$ gives
\[
 \left|\sum_j p_j\operatorname{Tr}(B_j^*Y^*V_jX)\right|
 \le\beta\|X\|_2\|Y\|_2 .
\]
Each $Y^*V_jX$ is trace class. Choosing $B_j$ to be the partial isometry in its polar decomposition independently at each column gives \eqref{eq:traceclass}. Conversely trace duality gives the displayed estimate for arbitrary contractions from \eqref{eq:traceclass}, which recovers \eqref{eq:coeff} on arbitrary conjugate Hilbert spaces.
\end{proof}

\subsection{Finite subspaces}
Let $P$ be a rank-$m$ projection on $\mathcal H_-$, and take $X=Y=P$. Then
\[
 \sum_j p_j\|P V_j P\|_1\le\beta m.
\]
Every singular value of $P V_jP$ is in $[0,1]$, so its square is at most its first power. Orthogonal decomposition of $V_j P$ therefore gives
\begin{equation}\label{eq:escape}
 \sum_j p_j\|(I-P)V_jP\|_2^2
 =m-\sum_jp_j\|P V_jP\|_2^2\ge(1-\beta)m .
\end{equation}
In particular, if $\beta<1$ there is no nonzero finite-dimensional invariant subspace in the negative sector. More quantitatively,
\[
 \sum_j p_j\|[P,V_j]\|_2^2\ge 2(1-\beta)\|P\|_2^2 .
\]
Indeed the two off-diagonal blocks of $V_j$ relative to $P$ are adjoints. The lower bound is uniform in the dimension of the trial subspace.

\subsection{Conjugation and change of distribution}
Consider the operator
\[
 \Phi_p(X)=\sum_j p_j U_j X U_j^* .
\]
Every summand preserves the subspace of $\hs(\mathcal H)$ consisting of operators with range in $\mathcal H_-$. On this subspace use \eqref{eq:coeff} with the second factor $\overline{\mathcal H}$ and coefficients $\overline{U_j}$. We obtain
\begin{equation}\label{eq:hs}
 \|\Phi_p(X)\|_2\le\beta\|X\|_2 .
\end{equation}
This controls both ends of the spectrum without adding a holding probability. Infinite-dimensional examples of strict Hilbert--Schmidt contraction appear in the work of Gross and Eisert \cite{GE}. The estimate here uses the given generators and the same constant for all representations.

For another probability vector $q$ satisfying $q_j\ge\kappa p_j$ with $0<\kappa\le1$, write $\Phi_q=\kappa\Phi_p+\sum_j(q_j-\kappa p_j)\operatorname{Ad}(U_j)$. The triangle inequality gives
\begin{equation}\label{eq:change}
 \|\Phi_q(X)\|_2\le\bigl(1-\kappa(1-\beta)\bigr)\|X\|_2 .
\end{equation}
Uniform incidence sampling and uniform column sampling need not agree. For the latter, with $n$ columns, one may take $\kappa=(n\max_jp_j)^{-1}$. If successive steps use distributions $q^{(a)}$ with comparison constants $\kappa_a$, the corresponding factors in \eqref{eq:change} multiply. No commutation between the successive averages is needed.

\section{Entropy and finite-dimensional concentration}\label{sec:entropy}

The sign selects a subspace on which the estimate holds even for positive operators of trace one. We use two functionals on this cone,
\[
 S_2(\rho)=-\log\operatorname{Tr}(\rho^2),\qquad
 S(\rho)=\sum_i -\lambda_i\log\lambda_i ,
\]
where the $\lambda_i$ are the eigenvalues of $\rho$ with multiplicity, $0\log0=0$, and the logarithm is natural. The second sum may be infinite.

\begin{theorem}\label{cor:entropy}
Assume $\beta<1$. Let $\rho$ be a density operator supported on $\mathcal H_-$, put $\rho_t=\Phi_p^t(\rho)$ and $r=-2\log\beta$. For every integer $t\ge0$,
\begin{align}
 \operatorname{Tr}(\rho_t^2)&\le\beta^{2t}\operatorname{Tr}(\rho^2),\label{eq:purity}\\
 S_2(\rho_t)&\ge S_2(\rho)+t\,r,\label{eq:second}\\
 S(\rho)+t\,r&\le S(\rho_t)\le S(\rho)+tH(p),\label{eq:first}
\end{align}
where $H(p)=-\sum_jp_j\log p_j$. The bounds in \eqref{eq:first} hold in the extended nonnegative reals. In particular every finite-entropy input has finite entropy after finitely many steps.
\end{theorem}

\begin{proof}
Positivity, the trace and support in the negative sector are preserved under each of the conjugations and hence under their average. The square of the Hilbert--Schmidt norm of a density operator is its purity. Thus \eqref{eq:hs} implies \eqref{eq:purity}, and taking negative logarithms gives \eqref{eq:second}.

The inequality $S\ge S_2$ by itself would yield only $S(\rho_t)\ge S_2(\rho)+t\,r$. To retain $S(\rho)$ as the initial term, we apply \eqref{eq:hs} to the positive square root of the input. We give the one-step argument.

Set $\sigma=\Phi_p(\rho)$. We may work on the closed linear span of the translates of the support of $\rho$ under the countable group. This is a separable reducing subspace because a positive trace-class operator has separable support. Choose spectral bases $(e_i)$ and $(f_k)$ of $\rho$ and $\sigma$ there, with eigenvalues $\lambda_i$ and $\nu_k$, including bases of their kernels. Define
\[
 T_{ki}=\sum_j p_j|\langle e_i,U_j f_k\rangle|^2 .
\]
Parseval's identity in each basis shows that both row and column sums are one. Self-adjointness of the $U_j$ gives $\sum_iT_{ki}\lambda_i=\nu_k$. Hence the arrays
\[
 P_{ki}=T_{ki}\lambda_i,\qquad Q_{ki}=T_{ki}\nu_k
\]
are probability distributions. Their affinity is
\begin{align*}
 \sum_{k,i}\sqrt{P_{ki}Q_{ki}}
 &=\sum_k\sqrt{\nu_k}\,\langle f_k,\Phi_p(\sqrt\rho)f_k\rangle\\
 &=\operatorname{Tr}\!\left(\sqrt\sigma\,\Phi_p(\sqrt\rho)\right)\\
 &\le \|\sqrt\sigma\|_2\|\Phi_p(\sqrt\rho)\|_2\le\beta .
\end{align*}
Here $\sqrt\rho$ has range in the same sector, and the two square roots have Hilbert--Schmidt norm one. The summands in the first line are nonnegative, so the expansion is legitimate without an entropy assumption.

If $S(\sigma)$ is finite, then for $P_{ki}>0$ also $\nu_k>0$, and
\[
 \log\sqrt{Q_{ki}/P_{ki}}=\tfrac12(\log\nu_k-\log\lambda_i).
\]
The negative part is integrable under $P$, with integral at most $S(\sigma)/2$. The positive part is bounded in integral by the affinity, since $\log^+ x\le x$. It follows that $S(\rho)$ is finite too. Jensen's inequality now gives
\[
 \tfrac12(S(\rho)-S(\sigma))
 =\sum_{P_{ki}>0}P_{ki}\log\sqrt{Q_{ki}/P_{ki}}
 \le \log\sum_{k,i}\sqrt{P_{ki}Q_{ki}}\le\log\beta .
\]
If $S(\sigma)$ is infinite, the extended-real lower bound holds directly. This avoids any subtraction of two infinite entropies.

For the upper bound apply the entropy-of-mixing inequality \cite{Sh} to the finite ensemble $(p_j,U_j\rho U_j^*)$. All its members have the same spectrum, so $S(\sigma)\le S(\rho)+H(p)$. Iterating the one-step inequalities proves \eqref{eq:first}.
\end{proof}

\begin{corollary}\label{cor:capture}
Let $P_t$ be any finite-rank orthogonal projection and put $a_t=\operatorname{Tr}(P_t\rho_t)$. Then
\[
 \operatorname{rank}(P_t)\ge
 a_t^2\,\frac{\beta^{-2t}}{\operatorname{Tr}(\rho^2)} .
\]
\end{corollary}
\begin{proof}
Hilbert--Schmidt Cauchy--Schwarz gives
$a_t^2\le\operatorname{Tr}(P_t^2)\operatorname{Tr}(\rho_t^2)$.
Use \eqref{eq:purity}.
\end{proof}

The projection may depend on time and on the evolved state. For example, in the regular representation of the fixed system, take the rank-one state of $(\delta_1-\delta_J)/\sqrt2$. Its initial entropy is zero and its purity is one. Any subspace carrying half of the mass at time $t$ must have dimension at least $\beta^{-2t}/4$. On the other hand a prescribed sequence of columns gives a product of unitaries, and the corresponding state stays pure. The bounds concern the average obtained by forgetting the column sequence.

\section{Counting the surviving relations}\label{sec:scale}

The value estimate gives a positive rate for the fixed system. We next show that the rate obtained in this way is necessarily very small. Counting the labels in \eqref{eq:families} would not justify a lower bound for $M$. Different labels could give the same ordered word, and an entire relator could disappear under cyclic reduction. We construct a family which can be decoded after both operations.

\subsection{Colours and balanced words}
Work in the first copy of the root generators. Give $u_{ij,c}$ the colour of its coefficient $c$, ignoring the root and the sign of the letter. Number the six elements of $T$ from $1$ to $6$. Only these nonempty coefficients will occur in the family. If $L,R$ are the colour lists of two signed words, the colour list of their commutator, before free reduction, is
\[
 \mathcal B(L,R)=L\,R\,L^{\rm rev}R^{\rm rev}.
\]
In particular the colour sequence in \eqref{eq:binary} depends on the input coefficients and the splitting rule alone.

Let $(a,b,c,d)$ be any permutation of $1,2,3,4$. With this palette encode a single bit by the four coefficient colours
\[
 0\longmapsto(a,6,b,5),\qquad
 1\longmapsto(a,5,b,6).
\]
For $2^n$ bits, $n\ge1$, encode the first half with palette $(a,c,b,d)$ and the second with $(b,d,c,a)$. Concatenate the two coefficient strings in this order. The resulting string has length $4\cdot2^n$. Denote the expanded colour list by $C_n$ with the palette and bits understood, using balanced commutator expansion also at the last split.

\begin{lemma}\label{lem:colour}
For each fixed palette and $n\ge0$, the expanded list $C_n$ has length $16\cdot4^n$, starts in colour $a$, ends in colour $b$, and has no equal cyclic neighbours. The input bits are determined by the list.
\end{lemma}
\begin{proof}
For one bit the list is
\[
 \mathcal B\bigl(\mathcal B([a],[x]),\mathcal B([b],[y])\bigr)
 \qquad\text{with }\{x,y\}=\{5,6\}.
\]
Its four successive segments are
\[
 (a,x,a,x),\quad (b,y,b,y),\quad (x,a,x,a),\quad (y,b,y,b).
\]
The assertions follow by inspection, and the second colour recovers the bit.

At the next split the two lists have endpoints $(a,c)$ and $(b,d)$. Inside the four segments of $\mathcal B$ there are no repetitions at adjacent positions by induction. The three joins and the cyclic join have colour pairs
\[
 (c,b),\qquad(d,c),\qquad(a,d),\qquad(b,a).
\]
All four pairs have distinct entries. The new endpoints are $a,b$ and the length is four times the previous length. The first half of the new list consists exactly of the two child lists in order. Their lengths and palettes are known, so both can be decoded by induction.
\end{proof}

\subsection{A lower bound after deduplication}
\begin{proposition}\label{prop:size}
The word list of Section~\ref{sec:literal} satisfies
\[
 M\ge2^{278}.
\]
For the uniform incidence distribution, with $\beta=2\wstar-1$ and $r=-2\log\beta$,
\begin{equation}\label{eq:ceiling}
 0<4(1-\wstar)\le r\le\frac{4}{9M-2}<10^{-84}.
\end{equation}
\end{proposition}
\begin{proof}
Take $256$ bits with initial palette $(1,2,3,4)$, and use the two encoded halves as operands of family $\mathrm C_l$ in \eqref{eq:families}, with roots $(1,3)$ and $(2,3)$. Each half contains $128$ bits, hence $512$ coefficient letters. These lengths are admissible since the first is strictly below $650$ and the second is at most $650$. No use is made of a length-$1024$ coefficient in family $\mathrm A$.

The outer commutator has precisely the colour list $C_8$. Distinct adjacent colours exclude cancellation of inverse letters. Distinct first and last colours also exclude cyclic trimming. The resulting signed word has length $16\cdot4^8=2^{20}$. A spelled letter carries the colour of its source generator, so spelling repeats each colour four times even for a negative letter. Reading one colour in each block recovers $C_8$. Consequently two different bit strings give distinct ordered wheel words, each of length $2^{22}$. They contribute at least $2^{256}2^{22}$ to $M$.

By Theorem~\ref{th:main}, $\beta\ge1-2/(9M)$. The inequalities $-\log\beta\ge1-\beta$ and $\log(1/\beta)\le1/\beta-1$ now give
\[
 2(1-\beta)\le r\le
 2\left(\frac1{1-2/(9M)}-1\right)=\frac4{9M-2}.
\]
The numerical comparison is the integer inequality $4\cdot10^{84}<9\cdot2^{278}-2$.
\end{proof}

In particular, the lower bound $t\,r$ alone cannot certify one nat of entropy gain in $10^{84}$ steps. This places a limitation on the use of the value as a proxy for an operator norm. It gives no upper bound of that order on the entropy actually produced by one application of $\Phi_p$.

\subsection{Dependence on sampling}
There is a more local reason for the poor value estimate. For a distribution $\mu$ on incidences set
\[
 c_i=\min_{j\in S_i}\mu(i,j).
\]
The argument for \eqref{eq:classical} gives, on any finite system,
\[
 1-\omega_{\rm c}(\mu)=\min_{x\in\F_2^n}
             \sum_{i\,:\,(Ax)_i\ne b_i}c_i.
\]
Indeed, a violated row can be repaired at its least expensive position. In our system this minimization has an exact solution for every distribution, even one with zero weights.

\begin{proposition}\label{prop:weighted}
Let $\mathcal O$ be the twelve rows of the odd wheel. Then
\[
 1-\omega_{\rm c}(\mu)=\min_{i\in\mathcal O}c_i.
\]
\end{proposition}
\begin{proof}
The parity calculation forces at least one violation in $\mathcal O$. For the converse keep all old columns zero and all auxiliary columns of even wheels zero. In $\mathcal O$ form the graph whose vertices are rows and whose edges are the local columns, each joining its two occurrences. Denote the three vertices at a position by $A_i,B_i,C_i$ in the order of \eqref{eq:rows}. Then $\alpha_i$ joins $A_i$ to $B_{i-1}$, $\beta_i$ joins $A_i$ to $B_i$, $\gamma_i$ joins $B_i$ to $C_i$, and $\delta_i$ joins $C_i$ to $C_{i-1}$. Thus the graph is connected.

Starting from zero, the single violation is at $A_0$. Choose a path from $A_0$ to a vertex minimizing $c_i$ and flip the columns on this path. At every internal vertex the parity changes twice. Only the two endpoints change parity once, leaving exactly the chosen violation. For the trivial path nothing is changed. The weighted formula proves the claim.
\end{proof}

This calculation distinguishes the local parity obstruction from the global obstruction to matrix approximation. For example, concentrating the distribution on the odd wheel increases the cost of a classical repair, but the argument using the full presentation then loses its hypothesis of full support. The following calculation gives a complementary estimate for the tensor value.

\subsection{A four-dimensional comparison}
The parity obstruction on the odd wheel alone does not force a loss in the finite-dimensional tensor model. The following calculation makes the effect of changing the measure explicit.

\begin{proposition}\label{prop:weightbound}
Let $s$ be the total probability of the incidences in $\mathcal O$. Then
\[
 1-\wstar(B,\mu)\le\min\left\{\frac{s}{36},\frac{1-s}{2}\right\}
 \le\frac1{38}
\]
for the fixed binary system $B$ and every incidence distribution $\mu$.
\end{proposition}

\begin{proof}
The first bound $s/36$ follows from Proposition~\ref{prop:weighted}. For the other bound, put
\[
 I=I_2,\quad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Use the notation $AB$ for $A\otimes B$ in the following table of self-adjoint unitaries:
\[
\begin{array}{c|ccccc}
 i & z_i & \alpha_i & \beta_i & \gamma_i & \delta_i\\ \hline
 0 & IZ & ZI & -ZZ & YX & IX\\
 1 & -XY & -XY & II & IZ & YI\\
 2 & IZ & IZ & II & YZ & YZ\\
 3 & -XY & YZ & ZX & IX & II
\end{array}
\]
In particular the assignments agree at the repeated old letters. By the ordinary matrix identities $XY=\mathrm i Z$, $YZ=\mathrm i X$ and $ZX=\mathrm i Y$, the products $\alpha_i\beta_i$ are respectively $-IZ,-XY,IZ,-XY$ in tensor notation. The lists of products $\alpha_{i+1}\beta_i$ and $\delta_i\delta_{i+1}$ both equal $(YX,IZ,YZ,IX)$. Thus the twelve triple products have the prescribed signs and the triple argument in Theorem~\ref{th:wheel} gives commutativity.

Use the vector $\xi=\frac12\sum_{k=1}^4 e_k\otimes e_k$ in the standard bases. For each of the twelve rows the first participant uses the joint spectral projections. The second uses transposes of the single-column spectral projections. The identity $(T\otimes I)\xi=(I\otimes T^{\mathsf T})\xi$ gives agreement with certainty, and the row products give validity. Assign any binary measurement to each column absent from the table.

On every other row the first participant chooses uniformly among the four even assignments, independently of the second response. Each individual bit is then uniform, giving conditional success probability $1/2$ even on a column shared with the odd wheel. The total success probability is $(1+s)/2$. The two bounds meet at $s=18/19$, proving the last assertion.
\end{proof}

In particular a distribution carried by the odd wheel gives tensor value one despite the classical obstruction for full support on its thirty-six incidences. The additional relations are essential to the passage from classical inconsistency to failure of matrix approximation.

\section{Summary and outlook}

The construction separates two questions about the same central sign. To see that the sign survives, one follows products of letters along a wheel and realizes the partial products by permutations. To see that it disappears in matrix approximations, one restricts to an amalgamated double in which two copies of an element outside the amalgam have equal images. The HNN relation links these two statements.

\subsection*{Approximation under the inclusion}
Corollary~\ref{cor:finite} gives exact extension of finite quotients up to a faithful enlargement of the target. The comparison for approximate unitary representations runs in the reverse direction. Is the inclusion
\[
 R_{\rm mat}(K)\subseteq K\cap R_{\rm mat}(\Gamma_{\W})
\]
always an equality for the wheel construction? A positive answer would require enough representations of the larger group to distinguish every element distinguished by a matrix ultraproduct of the smaller group. The permutation construction uses the underlying set of the quotient twice. Applied to an infinite matrix image, it gives no control of normalized matrix traces.

\subsection*{Norms and presentation size}
Let $\lambda_-(p)$ be the supremum of the operator norms of the conjugation averages on $\hs(\mathcal H_-)$ over representations with nonzero negative sector. Theorem~\ref{th:walk} gives $\lambda_-(p)\le 2\wstar-1$. Can one bound $\lambda_-(p)$ directly from the relative commutants of the source pair? Such a bound might avoid the loss due to the number of incidences in Proposition~\ref{prop:size}.

A different approach is to shorten the presentation before introducing auxiliary columns. Theorem~\ref{th:wheel} allows one to choose a word list without imposing conditions on the parity of adjacent letters. Shortening it changes the sampling measure. Propositions~\ref{prop:weighted} and~\ref{prop:weightbound} show why length alone is an incomplete measure of the resulting separation.

\subsection*{Formal verification and provenance}
A Lean~4 formalization of the fixed system establishes nontriviality of its central sign, the obstruction to matrix approximation and the strict separation of the two operator values. It also verifies the conjugation estimate, the entropy bounds and the size estimate for this system. The general wheel embedding, the assertions concerning profinite topology, the explicit restriction constants and the arbitrary-coefficient form of Theorem~\ref{th:walk} are mathematical arguments in this article. The finite estimate in Proposition~\ref{prop:finite} uses Haar averages and has different constants from the formalized comparison. The authors used generative AI extensively in proof exploration, formalization and manuscript preparation.

\end{document}